\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,margin=1.02in]{geometry}
\usepackage[nomath]{lmodern}
\usepackage{amsmath,amssymb,xcolor,hyperref}
\definecolor{ink}{RGB}{22,65,102}
\definecolor{accent}{RGB}{186,75,30}
\hypersetup{pdftitle={Erdős Problem 732: The Second Term in the Count of Block-Size Profiles},
pdfauthor={C. M. Hong},colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfstartview=FitH}
\ifdefined\pdfgentounicode
\input glyphtounicode
\fi
\newtheorem*{mainthm}{Theorem}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1}\enspace}

\newcommand{\problem}[1]{\href{https://www.erdosproblems.com/732}{#1}}

\IfFileExists{Erdos_732_The_Second_Term_Source_and_Checks.zip}{%
\immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Erdos_732_The_Second_Term_Source_and_Checks.zip} >>} file {Erdos_732_The_Second_Term_Source_and_Checks.zip}%
\edef\efstream{\the\pdflastobj}%
\immediate\pdfobj{<< /Type /Filespec /F (Erdos_732_The_Second_Term_Source_and_Checks.zip) /UF (Erdos_732_The_Second_Term_Source_and_Checks.zip) /Desc (Manuscripts and supporting files) /EF << /F \efstream\space 0 R >> >>}%
\edef\effile{\the\pdflastobj}%
\pdfnames{ /EmbeddedFiles << /Names [(Erdos_732_The_Second_Term_Source_and_Checks.zip) \effile\space 0 R] >> }}{}
\title[Erd\H{o}s Problem 732]{Erd\H{o}s Problem 732:\\ The Second Term in the Count of Block-Size Profiles}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{28 December 2026}
\thanks{Zenodo DOI \href{https://doi.org/10.5281/zenodo.25701801}{10.5281/zenodo.25701801}.}
\begin{document}
\begin{abstract}
Let $F(n)$ count the multisets of block sizes of pairwise balanced designs on $n$ points. Colbourn, Phelps and R\"odl~\cite{CPR} determined the order of growth of $\log F(n)$ in \problem{Erd\H{o}s Problem 732}. Alon~\cite{Alon} obtained the lower coefficient $1/2$ of $\sqrt n\log n$. We derive the matching upper bound and estimate the next term. Writing $\log F(n)=\tfrac12\sqrt n\log n+c(n)\sqrt n$, we prove $2-o(1)\le c(n)\le 3+O(1/\sqrt{\log n})$. Along powers of four the lower limit of $c(n)$ exceeds $2.41598$. We also bound the count for at most $d$ distinct sizes. Lean~4 verifies the theorem and the finite bounds.
\end{abstract}
\maketitle
In a pairwise balanced design on $n$ points, each pair belongs to exactly one block and every block has size at least two. The multiset of block sizes is its \emph{profile}. We count profiles, leaving aside the question of which multisets occur. With natural logarithms, write
\[
 \log F(n)=\tfrac12\sqrt n\log n+c(n)\sqrt n.
\]
\begin{mainthm}
As $n\to\infty$,
\[
 2-o(1)\le c(n)\le3+O(1/\sqrt{\log n}),\qquad
 \liminf_{h\to\infty}c(4^h)\ge1+\sum_{j\ge0}\frac{\log(6\cdot2^j-5)}{2^{j+1}}>2.41598 .
\]
\end{mainthm}
\section{A finite count by number of sizes}
Let $F_d(n)$ count profiles with at most $d$ distinct sizes, counting size two when present. Put $L=\pi\sqrt{2/3}$. For a prime $q$ and integers $r,d\ge1$ with $d<q$ and $q^2\le n\le r^2$,
\begin{equation}\label{finite}
 q^{d-1}\le\binom{q^2+q+d-1}{d-1}\le F_d(n)\le r^{\min(d,r)}e^{(10/3+L)r},
 \qquad F(n)<r^r e^{(3+L)r}.
\end{equation}
The upper bounds require only $n\le r^2$, and only sizes through $r+1$ need count toward $d$. In particular $|\log F_d(q^2)-d\log q|\le(10/3+L)q<5.9q$ for $1\le d<q$.

\subhead{The affine lower bound.}
Assign any multiset of $M=q^2+q$ sizes from $\{2,\ldots,d+1\}$ to the $M$ lines of the affine plane $\mathbb F_q^2$. Keep that many points on each line. No pair is repeated. Include the remaining $n-q^2$ points and add all uncovered pairs as blocks. The profile retains every multiplicity above two, and subtracting their sum from $M$ recovers the original number of twos. Stars and bars gives the binomial coefficient in~\eqref{finite}, at least $q^{2(d-1)}/(d-1)!\ge q^{d-1}$.

\subhead{Weighted stars and bars.}
For positive integer weights $w_i$, the number of positive integer vectors satisfying $\sum_{i=1}^k w_i m_i\le R$ is at most
\[
 \binom Rk\Big/\prod_i w_i\ \le\ \frac{R^k}{k!\prod_i w_i}.
\]
Indeed, replace $w_i m_i$ by any of the $w_i$ positive integers in $(w_i(m_i-1),w_i m_i]$. The resulting partial sums form a $k$-subset of $\{1,\ldots,R\}$. Differences and rounding up recover the original vector and every choice. For nonnegative vectors replace $R$ by $R+\sum w_i$.

\newpage
\subhead{Counting the small sizes.}
Call sizes $2,\ldots,r+1$ small. Let $m_s$ count blocks of size $s$. Counting ordered pairs gives $\sum_{j=1}^r j^2m_{j+1}\le n(n-1)\le r^4$. Fix $J=\{1\le j\le r:m_{j+1}>0\}$ with $D=|J|\le d$. The lemma bounds the count for this set by
\[
 \frac{r^{4D}}{D!\prod_{j\in J}j^2}
 \le r^{\min(d,r)}e^r\prod_{j\in J}\frac{r^2}{j^2},
 \qquad \frac{r^D}{D!}\le e^r .
\]
Summing the product over all subsets gives
\[
 \prod_{j=1}^r(1+r^2/j^2)
 \le \left(\frac{r^r}{r!}\right)^2\exp\left(\sum_{j=1}^r j^2/r^2\right)
 \le e^{7r/3}.
\]
Here $\sum j^2/r^2\le r/3+1$ and $e^r\ge\sum_{i=0}^r r^i/i!\ge2r^r/r!$ by the last two terms. Thus the small sizes contribute at most $r^{\min(d,r)}e^{10r/3}$. Section~2 supplies the factor $e^{Lr}$ for the remaining sizes. 

\section{The upper bound for the second term}
\subhead{The initial range of sizes.} Put $N=\lceil\sqrt n\rceil$. We separate the sizes at $N$. A profile with many blocks close to $N$ has little room for larger blocks. With few such blocks, the loss in the count of small sizes pays for the extra choices above $N$.

For $0\le r\le N$, since $\sum_{j\le r} j^2\le N^3$, the shifted lemma with weights $j^2$ bounds the count for $m_2,\ldots,m_{r+1}$ by
\[
 \frac{(N^4+N^3)^r}{(r!)^3}\le eN^r\left(\frac{N^r}{r!}\right)^3\le N^r e^{3N+1}.
\]
When $r=N$, the factor $e$ is absorbed by $2N^N/N!\le e^N$, giving strictly fewer than $N^N e^{3N}$ choices. Replacing $N$ by any integer $r\ge\sqrt n$ gives fewer than $r^r e^{3r}$ choices through $r+1$. 
\subhead{Partitions with power constraints.}
Let $P_p(M)$ count multisets of positive integers with multiplicities $v_j$ satisfying $\sum_{j\ge1}j^p v_j\le M$. For $p=1,2$ and $u>0$, Euler's product gives
\[
 \log P_p(M)\le uM+\log\prod_{j\ge1}(1-e^{-u j^p})^{-1}
 =uM+\sum_{k\ge1}\frac1k\sum_{j\ge1} e^{-ukj^p}.
\]
Indeed each admissible multiset contributes at least $e^{-uM}$, and the sums have nonnegative terms. The inner sum is at most $\int_0^\infty e^{-ukx^p}\,dx=C_p(uk)^{-1/p}$. Since $\sum_{k\ge1} k^{-1-1/p}$ converges, taking $u=M^{-p/(p+1)}$ for $M>0$ gives $\log P_p(M)=O(M^{1/(p+1)})$. For $M=0$ only the empty multiset occurs.

\subhead{Matching excess with weight.}
Give blocks weights $w_B\ge0$, with $W=\sum w_B>0$ and $S=\sum w_B|B|$. Distinct blocks meet at most once. By Cauchy--Schwarz and $(S-NW)^2\ge0$,
\[
 S^2\le N^2\sum_x\Big(\sum_{B\ni x}w_B\Big)^2\le N^2\Big(W^2+\sum_B w_B^2|B|\Big),
 \qquad S-NW\le\frac N{2W}\sum_B w_B^2|B|.
\]
Take the $t=\lceil N^{3/2}\rceil$ largest blocks of size at most $N$, padding with empty sets if necessary. Let $N-g$ be the least selected size. Give each selected block weight $N/t$, each block of size $N+e>N$ weight $e/(N+e)$, and the rest zero. This weight makes the two contributions of a large block identical,
\[
 w_B(|B|-N)=\frac{e^2}{N+e}=w_B^2|B|.
\]
The selected blocks contribute at least $-Ng$ to $S-NW$ and at most $N^3/t$ to the diagonal sum. Since $W\ge N$, writing $T=\sum_{e>0}m_{N+e}e^2/(N+e)$ gives
\[
 T-Ng\le S-NW\le\tfrac12(T+N^3/t),\qquad T\le2Ng+N^{3/2}.
\]
\newpage
\subhead{Counting the remaining choices.} The excesses $e\le N$ have square sum at most $2NT$, while those above $N$ have sum at most $2T$. The partition estimate therefore bounds the logarithm of the number of large profiles by
\[
 O((NT)^{1/3}+\sqrt T)=O(N^{2/3}g^{1/3}+N^{5/6}).
\]
At most $t$ blocks have sizes in $(N-g,N]$. Their multiplicities have log count at most
\[
 \log\binom{t+g}{g}\le\tfrac34g\log N+O(N^{3/4}),
\]
by the $g$th term of $(1+N^{-3/4})^{t+g}$. The initial sizes through $N-g$ have log count at most $(N-g)\log N+3N+1$. Including the next coordinate can only increase this bound. For fixed $g$ the total log count is thus at most
\[
 N\log N+3N+C N^{2/3}g^{1/3}-\tfrac14g\log N+O(N^{5/6})
\]
for an absolute constant $C$. Put $g=Ny/(\log N)^{3/2}$. Since $Cy^{1/3}-y/4$ is bounded above for $y\ge0$, we get
$\log F(n)\le N\log N+3N+O(N/\sqrt{\log N})$ even after summing over $N+1$ values of $g$. Replacing $N$ by $\sqrt n$ costs $O(\log n)$ in the main terms, proving the upper bound.

\subhead{The finite bound for large sizes.}
For the $t$ blocks larger than $r+1$, let $S$ be their total size. With unit weights the incidence inequality gives $S^2\le r^2(t^2+S)$. Hence $(S-rt)(S+rt)\le r^2S$, so $S-rt\le r^2$. The positive excesses $s-r-1$ therefore form a partition of at most $r^2$. Since $C_1=1$, taking $u=\pi/(\sqrt6\,r)$ in the product estimate gives
\[
 \log P_1(r^2)\le ur^2+\frac1u\sum_{k\ge1}\frac1{k^2}
 =ur^2+\frac{\pi^2}{6u}=Lr.
\]
Multiplying by the respective counts through $r+1$ proves both upper bounds in~\eqref{finite}.
\section{Cutting blocks to obtain the lower bounds}
\subhead{Counting the cuts.}
Start with blocks on at most $n$ points meeting pairwise in at most one point. Cut each into disjoint pieces. Following Alon~\cite[Theorem 4.5]{Alon}, shrink or discard pieces and add every uncovered pair as a block, including pairs involving extra points. The resulting profile records the multiplicity of every chosen size above two.

Fix $k$ and set $w=\lfloor q/k\rfloor$, $b=w-3$. Suppose we have $M_i=(a_i+o(1))q^2$ pieces of capacity $iw$ for $1\le i\le k$, with all $a_i>0$. For large $q$, shrink each piece of type $i$ to one of the $b+1$ sizes from $(i-1)w+3$ to $iw$. These intervals are disjoint. Stars and bars counts the multiplicities in each interval. Since $\binom{M_i+b}{b}\ge M_i^b/b!$, Stirling's formula gives
\begin{equation}\label{cut}
 \log F(n)\ge\sum_i\log\binom{M_i+b}{b}
 \ge q\log q+q\left(1+\frac1k\sum_i\log(ka_i)\right)+o(q).
\end{equation}

\subhead{Cut along permutation cycles.}
Choose a prime $q\le\sqrt n$ with $\sqrt n-q=O(\sqrt n/\log^2 n)$ by Dusart~\cite[Prop.~6.8]{D}, applied at $x=\sqrt n\,(1-1/\log^2\sqrt n)$ for large $n$. Thus $q\log q=\sqrt n\log\sqrt n+o(\sqrt n)$. Distribute $q^2$ affine lines of $\mathbb F_q^2$ evenly among the permutations of $k$ letters, dropping leftovers. For every cycle of length $i$ cut off $iw$ points of the assigned line. The pieces fit because the cycle lengths sum to $k$. For example, a permutation with cycles of lengths $3,2,2$ on seven letters contributes one piece of size $\lfloor3q/7\rfloor$ and two of size $\lfloor2q/7\rfloor$.

Across all permutations there are $\binom ki(i-1)!(k-i)!=k!/i$ cycles of length $i$. Thus $a_i=1/i$ in~\eqref{cut}. Letting $k\to\infty$ now gives
\[
 \liminf_{n\to\infty} c(n)\ge\lim_{k\to\infty}\left(1+\frac1k\log\frac{k^k}{k!}\right)=2 .
\]

\newpage
\subhead{Repeated halving in characteristic two.}
For $n=q^2$ with $q=2^h$, we can supply blocks at many scales. On $\mathbb F_q^2$ the map
\[
 (c,s)\longmapsto(x,y)=(cs,cs^2)
\]
is additive in each variable separately. Away from the axes the inverse is $s=y/x$, $c=x/s$.

Fix $J\ge0$ and take $h\ge J+2$. Choose nested additive subgroups $H_j$ of sizes $q/2^j$ by successively deleting basis vectors over $\mathbb F_2$. For $j=0,\ldots,J$, in $H_j^2$ first remove the columns $c\in H_j\setminus H_{j+1}$, then the remaining rows $s\in H_j\setminus H_{j+1}$. This leaves $H_{j+1}^2$. The removed lines map to additive subgroups meeting only at zero, even across levels. Each nonzero image determines $(c,s)$ and hence the line. Cosets of one subgroup are disjoint or equal. Cosets of different subgroups meet at most once, since the difference of two common points lies in both subgroups.

Writing $b=q/2^j$, we have $b/2$ columns of size $b$ and $b/2$ rows of size $b/2$. Taking all cosets gives $q^2/2$ blocks of size $b$ and $q^2$ of size $b/2$. Discard the rows from the last step $J$. Grouping the remaining blocks by size gives $A_jq^2$ blocks of size $q/2^j$, with $A_0=1/2$ and $A_j=3/2$ for $1\le j\le J$.

\subhead{Two complementary pieces.}
Fix a power of two $k\ge 2^J$ and put $u_j=k/2^j$. Divide level $j$ evenly among cuts $(i,u_j-i)$ for $1\le i\le u_j$, discarding leftovers. Replace each part $a$ by $aw$ points and ignore zero parts. Each positive index below $u_j$ occurs twice and $u_j$ once. Thus for $u_{\ell+1}<i<u_\ell$ (set $u_{J+1}=0$),
\[
 ka_i=\sum_{j=0}^{\ell}2^{j+1}A_j=6\cdot2^\ell-5 .
\]
Apply~\eqref{cut} first as $h\to\infty$. Then let $k\to\infty$ with $J$ fixed. The $J+1$ endpoints have positive, bounded $ka_i$ for fixed $J$, so their share of the average vanishes. The intervals have proportions $2^{-\ell-1}$ for $\ell<J$ and $2^{-J}$ at $J$. Let $J\to\infty$ to obtain the series in the theorem. Keeping $0\le j\le26$ gives a lower bound of $2.41598050599$ including the initial $1$. To check it, extract powers of two, use $\log 2>0.6931471803$ and bound each remaining $\log x$ from below by $2\sum_{i=0}^5 z^{2i+1}/(2i+1)$, where $z=(x-1)/(x+1)$ and $1\le x<2$.
\subhead{Scope.}
For general $n$ the lower bound remains $2-o(1)$. The improvement uses $n=4^h$ and subgroups of index two. For odd primes $p$, the analogous map $f(c,s)=(cs,cs^p)$ over $\mathbb F_{p^h}$ identifies distinct pairs off the axes, since $f(-c,-s)=f(c,s)$.
\subhead{Formal verification.}
The Lean~4 archive proves the theorem and~\eqref{finite} from the definition of a design. It gives $c(n)\le3+180/\sqrt{\log n}$ for $\log n\ge1024$. The formal proof uses a single weighted product for the upper bound and \href{https://github.com/TauCetiProject/TauCeti/tree/v4.37.0}{Tau Ceti}'s quantitative prime number theorem for the lower bound. The proofs use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.


\begingroup
\begin{thebibliography}{9}\raggedright\setlength{\itemsep}{1.5pt}
\bibitem{CPR} C. J. Colbourn, K. T. Phelps and V. R\"odl, \href{https://doi.org/10.4153/CMB-1984-057-0}{Block sizes in pairwise balanced designs}, Canad. Math. Bull. \textbf{27} (1984), 375--380, Thm.~3.3.
\bibitem{Alon} N. Alon, \href{https://doi.org/10.1007/978-3-032-18810-6_2}{Problems and results in extremal combinatorics--V}, in \emph{Sum(m)it280} (2026), 13--29, \href{https://web.math.princeton.edu/~nalon/PDFS/sum280.pdf}{\S4}.
\bibitem{D} P. Dusart, \href{https://arxiv.org/abs/1002.0442}{Estimates of some functions over primes without R.H.}, arXiv:1002.0442 (2010), Prop.~6.8.
\end{thebibliography}
\endgroup
\end{document}